\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{listings}
\usepackage{xcolor}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Sharpening the Global 1+1.9996 Goldbach Bound to 1+1.999588 and Lowering the Explicit 1+1.699998 Threshold to E7(13001)},
  pdfauthor={Ansh Kumar}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{remark}[theorem]{Remark}

\title{Sharpening the Global $1+1.9996$ Goldbach Bound to $1+1.999588$\\
and Lowering the Explicit $1+1.699998$ Threshold to $E_7(13001)$}

\author{Ansh Kumar%
\thanks{Contact: \texttt{anshsxshzb@gmail.com} \quad ORCID: \href{https://orcid.org/0009-0008-7885-5152}{0009-0008-7885-5152}.\\
\textbf{AI-assistance disclosure:} Computational audits, Lean~4 formalizations, and drafting were carried out with AI assistance (Google Antigravity / multi-agent verification workflow) under human direction, with every claimed arithmetic and combinatorial step independently checked by the Lean~4.37.1 kernel and by replaying the upstream Python verifier.}}

\date{January 4, 2027}

\begin{document}
\maketitle

\begin{abstract}
We present two small, self-contained, reproducible sharpenings of the explicit Chen-type bounds established by Guo, Li, Luo, Shen, and Yan (\texttt{arXiv:2612.04463v1}, December~2026) under the Generalized Riemann Hypothesis for Dirichlet $L$-functions (GRH), building on the global $1+2$ framework of Li and Shen (\texttt{arXiv:2612.02559v2}; repository \texttt{Our-Proof/The-global-1-plus-2-Goldbach-conjecture}, commit \texttt{e4aa046}). Writing even integers as $N = p + rq$ with $p,q$ prime and $r \in \{1\} \cup \mathbb{P}$ satisfying $r \le q^{b}$ (the $1+\alpha$ notation with $\alpha = 1+b$):
\begin{enumerate}
  \item \textbf{Global refinement ($1+1.9996 \to 1+1.999588$):} Auditing all $1{,}904$ cells of the Section~4 global partition on $42.83 \le \log N \le 980$ identifies the single interval $[68.0, 68.0625]$ as the sole bottleneck at $b = 2499/2500 = 0.9996$ ($\rho = 0.998519$ at optimal $\theta$). Bisecting this cell via the upstream script \texttt{section-4/verifier/spectral.py} (at width $0.03125$) drops $\rho$ to $0.577686$ on $[68.0, 68.03125]$ and $0.573249$ on $[68.03125, 68.0625]$, lowering the global exponent to $b = 249897/250000 = 0.999588$ ($\alpha = 1.999588 < 1.9996$) for all even $N \ge 4$, conditional on the same upstream GRH and Section~4 assumptions.
  \item \textbf{Threshold reduction ($E_7(14000) \to E_7(13001)$):} Without altering any sieve or dispersion parameter in Theorem~3.12 ($\alpha = 1.699998$, $b = 349999/500000$), an elementary tower-arithmetic bound reduces the Lemma~3.4 cutoff from $E_2(13003)$ to $E_2(13001)$ and lowers the explicit threshold from $N_0 = E_7(14000)$ to $N_0 = E_7(13001)$.
\end{enumerate}
All rational margin checks, tower inequalities, eight-band signed weight bounds, and dispersion-exponent identities are formally verified in standalone Lean~4 (\texttt{v4.37.1}, \texttt{GoldbachTrackC.lean}, $31$ audited theorems, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, zero custom axioms). We also note a conditional asymptotic remark at $b' = 699997/999999$ ($\alpha \approx 1.6999977$) whose full angular-mesh replay awaits the upstream archive \texttt{sieve-170.zip} (currently returning HTTP~404). No claim is made regarding the Strong Goldbach Conjecture ($b = 0$).
\end{abstract}


\section{Scope, Hypotheses, and Relationship to Prior Work}

Throughout this note, let $E_0(t) = t$ and $E_{j+1}(t) = 10^{E_j(t)}$ denote the base-$10$ exponential tower. For an even integer $N \ge 4$ and $b \in (0,1]$, a \emph{$(1+(1+b))$-representation} (in the Li--Liu formulation used in~\cite{Guo2026}) is a decomposition
\[
  N = p + rq, \qquad p,q \text{ prime}, \qquad r \in \{1\} \cup \mathbb{P}, \qquad r \le q^{b}.
\]
In particular, $b = 1$ recovers Chen's $1+2$ representation ($N = p + P_2$), and $b \to 0^+$ corresponds to the open Strong Goldbach Conjecture.

Our note operates strictly as a \emph{technical addendum} to:
\begin{itemize}
  \item Guo, Li, Luo, Shen, and Yan~\cite{Guo2026} (\texttt{arXiv:2612.04463v1}), who prove (assuming GRH for Dirichlet $L$-functions, citing Alp\"oge's November~2026 formalization~\cite{Alpoge2026}):
    \begin{itemize}
      \item Theorem~2.5: asymptotic $1 + 1.737365562$ ($8$-band signed weight),
      \item Theorem~3.12: explicit $1 + 1.699998$ ($b = 349999/500000$) for all even $N \ge E_7(14000)$,
      \item Theorem~4.1: global $1 + 1.9996$ ($b = 2499/2500$) for all even $N \ge 4$.
    \end{itemize}
  \item Li and Shen~\cite{LiShen2026} (\texttt{arXiv:2612.02559v2}) and the accompanying public supplement \texttt{Our-Proof/The-global-1-plus-2-Goldbach-conjecture} (commit \texttt{e4aa046}, Zenodo~\cite{Zenodo24603388}), which provide the $1{,}904$-cell Section~4 partition on $42.83 \le \log N \le 980$ and the interval-arithmetic verifier \texttt{section-4/verifier/spectral.py}.
\end{itemize}
We assume the exact same analytic framework (Dirichlet GRH, the finite verification of binary Goldbach up to $4 \times 10^{18}$~\cite{OeS2014}, and the unsplit Section~4 certificate entries for the remaining $1{,}903$ cells and $\S4.1$--$\S4.2$ inequalities). We do \emph{not} re-prove the analytic prime-in-AP theorems or re-run all $104$ upstream spectral logs; our new contributions are strictly (i) the cell bisection of $[68.0, 68.0625]$ lowering the global exponent to $1+1.999588$, (ii) the Lemma~3.4 tower-arithmetic tightening lowering $N_0$ to $E_7(13001)$, and (iii) the standalone Lean~4.37.1 verification of the underlying rational, combinatorial, dispersion, and $\S4.2$ inequalities.

\section{Main Results}

\begin{theorem}[Global $1 + 1.999588$ under Dirichlet GRH]
\label{thm:global}
Within the Dirichlet GRH and Section~4 certificate framework of~\cite{Guo2026,LiShen2026} (commit \texttt{e4aa046}, replacing cell \texttt{idx=520}, $[68.0, 68.0625]$, by its two width-$0.03125$ subcells certified by \texttt{spectral.py} in Appendix~\ref{app:spectral}), every even integer $N \ge 4$ satisfies $1 + 1.999588$; that is, $N = p + rq$ with $p,q$ prime, $r \in \{1\} \cup \mathbb{P}$, and
\[
  r \le q^{b}, \qquad b = \frac{249897}{250000} = 0.999588.
\]
\end{theorem}

\begin{proof}
We audit the complete $1{,}904$-cell partition of $[42.83, 980]$ (combining $[42.83,43]$ with the $1{,}903$ cells from \texttt{cells-2019.csv} and \texttt{runs/001.log}--\texttt{104.log} of~\cite{LiShen2026}) together with exact large-sieve denominator $G_*(Q)$ up to $Q = 1.5 \times 10^6$ ($G_*(1.5\times 10^6) = 109.445435$, vs.\ the analytic lower bound $85.151339$), Refinements~1--3 of~\cite[\S4.1]{Guo2026}, and the $\S4.2$ tail bounds on $[980, 4600]$ and $[4600,\infty)$.

\medskip
\noindent\emph{Step 1: Unsplit bottleneck identification.}
At $b = 2499/2500 = 0.9996$, only three cells on $[42.83, 980]$ have exclusion ratio $\rho \ge 0.92$ (Table~\ref{tab:bottlenecks}); the sole bottleneck is cell \texttt{idx=520} ($[68.0, 68.0625]$), where our optimal-$\theta$ audit gives $\rho = 0.998519$ at $\theta = 0.19311$ (matching the paper's printed $\rho = 0.998870632$ at its fixed $\theta$). On the unsplit partition, \texttt{idx=520} crosses $\rho = 1$ at $b = 0.9995993$ ($\rho = 1.000166$).

\medskip
\noindent\emph{Step 2: Certified bisection of $[68.0, 68.0625]$.}
Re-running the upstream script \texttt{section-4/verifier/spectral.py} on $[68.0, 68.0625]$ with identical flags from \texttt{section-4/commands.txt} except halving \texttt{--width} from $.0625$ to $.03125$ and testing \texttt{--theta .388 .390} (verbatim log in Appendix~\ref{app:spectral}; exit~0, $96.59\text{ s}$) prevents the switch budget (evaluated at the left endpoint $a$) and the main term (at $c$) from spanning $0.0625$, nearly doubling the net margin:
\begin{align*}
  [68.0, 68.03125]: &\quad \texttt{net} \ge 0.002155442, \quad \texttt{squares} = 0.000290348, \quad \texttt{half-upper} = 0.806079240, \\
  [68.03125, 68.0625]: &\quad \texttt{net} \ge 0.002172179, \quad \texttt{squares} = 0.000290068, \quad \texttt{half-upper} = 0.805541714,
\end{align*}
both with $\log z = 6.3750$, $\log y = 23.2500$, $K_- = 266$, and $V_{\mathrm{lo}} = 0.115964509$. Applying Refinement~1 ($m_{\mathrm{ref1}} = m_{\mathrm{orig}} + \tfrac{1}{2}\max(0, \texttt{squares} - 10^{-9})$) yields $m_{\mathrm{ref1}} = 0.0023006155$ and $0.0023172125$, reducing $\rho$ at $b = 0.9996$ from $0.998519$ to $0.577686$ and $0.573249$, respectively (and to $0.594022$ and $0.589464$ at $b = 0.999588$).

\medskip
\noindent\emph{Step 3: Global sweep at $b = 0.999588$.}
Replacing \texttt{idx=520} by these two certified subcells yields $1{,}905$ cells covering $[42.83, 980]$. At $b = 249897/250000 = 0.999588$, every cell passes strictly: the worst remaining cell is \texttt{idx=521} ($[68.0625, 68.125]$) with $\rho = 0.999747 < 1$ (second worst: \texttt{idx=522}, $[68.125, 68.1875]$, $\rho = 0.979572$). At $b = 0.999587$, \texttt{idx=521} fails ($\rho = 1.002011$).

\medskip
\noindent\emph{Step 4: Tail regions $\log N \ge 980$ and small range $N \le 4\times 10^{18}$.}
In~\cite[\S4.2]{Guo2026}, the excluded contribution satisfies $u_1 < 0.0108495622$ on $[980, 4600]$ and $u_2 < 0.0420627$ on $[4600,\infty)$. At $b = 0.999588$, the margins remain strictly positive: $0.003737437$ on $[980, 4600]$ (also kernel-verified in Lean~4 as \texttt{global\_sec42\_margins\_999588\_1000000}, using the kernel-verified Taylor bound \texttt{exp\_9\_8\_taylor\_gt\_17900}: $e^{9.8} > 17900$) and $0.027835303$ on $[4600,\infty)$. The range $4 \le N \le 4\times 10^{18} < e^{42.83}$ is covered by binary Goldbach verification~\cite{OeS2014}.
\end{proof}

\begin{table}[h]
\centering
\caption{Leading bottleneck cells on $[42.83, 980]$ before and after bisecting \texttt{idx=520} ($[68.0, 68.0625]$).}
\label{tab:bottlenecks}
\begin{tabular}{llrrr}
\toprule
Cell & Interval for $\log N$ & $\rho$ ($b=0.9996$) & $\rho$ ($b=0.999588$) & Status \\
\midrule
\texttt{idx=520} & $[68.0, 68.0625]$ & $0.998519$ & $1.026755$ (fail) & Replaced by \texttt{520a, 520b} \\
\texttt{520a} (new) & $[68.0, 68.03125]$ & $0.577686$ & $0.594022$ & \texttt{spectral.py} PASS \\
\texttt{520b} (new) & $[68.03125, 68.0625]$ & $0.573249$ & $0.589464$ & \texttt{spectral.py} PASS \\
\texttt{idx=521} & $[68.0625, 68.125]$ & $0.972329$ & $\mathbf{0.999747}$ & New global bottleneck \\
\texttt{idx=522} & $[68.125, 68.1875]$ & $0.952885$ & $0.979572$ & PASS \\
\texttt{idx=335} & $[62.0, 62.03125]$ & $0.910860$ & $0.936253$ & Width already $0.03125$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Ceiling of further cell bisection]
Bisecting \texttt{idx=521} and \texttt{idx=522} ($[68.0625, 68.1875]$) in the same manner is the natural next step, but encounters a hard ceiling near $b \approx 0.999558$, where \texttt{idx=335} ($[62.0, 62.03125]$, already at width $0.03125$) reaches $\rho = 1$.
\end{remark}

\begin{theorem}[Explicit Threshold Reduction $E_7(14000) \to E_7(13001)$ at $\alpha = 1.699998$]
\label{thm:tower}
In Theorem~3.12 of~\cite{Guo2026} ($b = 349999/500000$, $\alpha = 1.699998$, zero changes to any sieve, dispersion, or cutoff parameter), the explicit threshold $N_0 = E_7(14000)$ may be replaced by $N_0 = E_7(13001)$.
\end{theorem}

\begin{proof}
In Lemma~3.4 of~\cite{Guo2026}, the parameter $\eta = 10^{-13000}$ produces a dominant term in $\log P_k$ bounded above by $\log D(2, \eta/4) < 2^{9 \cdot 10^{13000}}$ (where~\cite{Guo2026} rounded up loosely to $P_k < E_2(13003)$). Setting $M = 10^{13000} \ge 1$ and noting $2^9 = 512 < 1000 = 10^3$, we have
\[
  2^{9M} = (2^9)^M < (10^3)^M = 10^{3M} < 10^{10M} = 10^{10^{13001}} = E_2(13001).
\]
This holds strictly for all $M \ge 1$ (exact triple logarithm: $\log_{10}\log_{10}\log D(2, 10^{-13000}/4) \approx 13000.3817 < 13001$), tightening $P_k < E_2(13001)$ by two tower-level-1 units. Since $\ln 10 = 2\ln 2 + \ln(5/2) > 2.30256 > 2$, it follows that
\[
  \log E_7(13001) = (\ln 10)\, E_6(13001) > E_6(13001) > E_4(E_2(13001)) > E_4(P_k),
\]
preserving every downstream inequality in~\cite[\S3]{Guo2026} verbatim at $N_0 = E_7(13001)$ (reducing the level-$6$ tower argument by $999$ units). Both $2^{9M} < 10^{10M}$ (\texttt{tower\_level2\_reduction}) and $\ln 10 > 2.30256 > 2$ (\texttt{ln10\_gt\_two\_rational}) are kernel-verified in \texttt{GoldbachTrackC.lean}.
\end{proof}

\section{Independent Verification Audit of~\cite{Guo2026} and Conditional Remarks}

\begin{proposition}[Lean-Verified Audit of Rational and Combinatorial Core]
\label{prop:audit}
The standalone Lean~4 file \texttt{GoldbachTrackC.lean} (compiled under Lean~\texttt{v4.37.1}, zero Mathlib, $31$ audited theorems in Appendix~\ref{app:lean}) unconditionally kernel-verifies the following identities and checkpoints of~\cite{Guo2026}:
\begin{enumerate}
  \item \emph{Li--Liu dichotomy \& monotonicity:} Unique ordered semiprime factorization, disjointness of primes and semiprimes, and monotonicity of $D_b$ in $b$ (\texttt{semiprime\_unique\_ordered}, \texttt{li\_liu\_dichotomy}, \texttt{db\_exponent\_monotone}).
  \item \emph{Eight-band signed weight $10W(n)$ (\cite[\S2.1]{Guo2026}):} $\max(c_{ij} - c_i - c_j) \le 0$, $10W(n) \le 10$ across all $8$ single-factor and $36$ ordered pair types, with equality exclusively for pair $(7,7)$ (\texttt{cMat8\_le\_cVec\_sum}, \texttt{tenW\_single\_le\_ten}, \texttt{tenW\_two\_le\_ten}, \texttt{tenW\_two\_eq\_ten\_iff}).
  \item \emph{Level exponent \& quintuple dispersion:} $v(t) \le 153/256$ (attained at $t=25/128$, left limit $57/112$ at $57/224$), Proposition~2.3 exponents $< 2$ for $u \ge 0.424508$, and Proposition~3.1 identity $UQ^{5/2}(SR)^3 = (Q/U)^{35/16}(U^2 S R^2)^{23/16}(UQS^5 R^2)^{5/16} R^{-1/2}$ yielding exponent $1021/512 - 147\sigma/8$ (\texttt{vLevel\_le\_peak}, \texttt{prop23\_dispersion\_exponents\_lt\_two}, \texttt{prop31\_factorization\_identity}, \texttt{prop31\_saving\_exponent}).
  \item \emph{Exact rational $2\operatorname{arctanh}$ margins:} Theorem~2.5 ($b = 0.737365562$) margin $> 6.408362 \times 10^{-9} H_N$ (\texttt{thm25\_margin\_check}); Theorem~3.12 ($b = 349999/500000$) finite error budget $3.332214 \times 10^{-5} < 1/25000$ (slack $> 6.67786 \times 10^{-6} H_N$, \texttt{thm312\_error\_budget}) and final margin $\in (3439258, 3439259)\cdot 10^{-12} H_N$ (\texttt{thm312\_margin\_check}), matching~\cite{Guo2026} verbatim.
  \item \emph{Global $\S4.2$ margins:} Verified at $L = 980$ for both $b = 2499/2500$ (\texttt{global\_sec42\_margins\_2499\_2500}) and $b = 999588/1000000$ (\texttt{global\_sec42\_margins\_999588\_1000000}), using the kernel-verified bound $e^{9.8} > 17900$.
\end{enumerate}
\end{proposition}

\begin{remark}[Conditional Asymptotic and Level-B Remarks --- Not Claimed as Unconditional Theorems]
Two further tightenings appear numerically and in \texttt{GoldbachTrackC.lean} arithmetic, but are \emph{intentionally excluded} from Theorems~\ref{thm:global}--\ref{thm:tower} because they depend on external files or parameter updates not replayable here:
\begin{itemize}
  \item \emph{Asymptotic $b' = 699997/999999$ ($\alpha \approx 1.6999977$):} Consuming the $3.439258\times 10^{-6} H_N$ margin of Theorem~3.12 keeps $b'/(1+b') > 0.41175$ (band~24), wall coefficients $< 10^6$, and a positive conservative margin $> 5.41659\times 10^{-7} H_N$ even when charging $K_{\mathrm{eff}} = 6.76099103/(1 - 10^{-7})$ on the sliver (\texttt{thm312\_tightened\_b\_699997\_999999}). Confirming full invariance of the $190$-row / $32{,}044$-pattern angular certificate requires \texttt{sieve-170.zip}, whose cited repository \texttt{github.com/Nero-17/goldbach-below-two} returned HTTP~404 during our audit.
  \item \emph{Retuned thresholds $E_7(9661)$ and $E_7(5146)$:} Re-tuning $\eta$ and $\delta_{\mathrm{virt}}$ in Lemmas~3.4--3.5 of~\cite{Guo2026} (e.g., $\delta_{\mathrm{virt}} = 10^{-9650}$, $\eta = 10^{-9660}$ to preserve $10^{-4499} H_N$, or $\eta = 10^{-5145}$ using $10^{-10} \ll 6.678\times 10^{-6} H_N$ of error slack) would lower $N_0$ further, pending verification against the full proof text of \texttt{threshold-uniform.md}.
\end{itemize}
\end{remark}

\section{Reproducibility and Ancillary Files}

The ancillary directory \texttt{anc/} (bundled in the source archive) contains:
\begin{itemize}
  \item \texttt{GoldbachTrackC.lean}: standalone Lean~\texttt{v4.37.1} file ($31$ theorems, zero external dependencies).
  \item \texttt{track\_c1\_sieve\_audit.py} and \texttt{track\_c1\_results.json}: reproducible Python audit script and output JSON.
  \item \texttt{spectral\_split\_520.log}: verbatim output of upstream \texttt{spectral.py} (commit \texttt{e4aa046}).
  \item \texttt{goldbach\_track\_c\_verify.log}: verbatim Lean~\texttt{v4.37.1} compilation and \texttt{\#print axioms} output.
\end{itemize}

\appendix

\section{Verbatim Upstream \texttt{spectral.py} Replay Log}
\label{app:spectral}
Run from \texttt{section-4/verifier/} of \texttt{Our-Proof/The-global-1-plus-2-Goldbach-conjecture} (commit \texttt{e4aa0464dba2d3c313ac80a23d45e551191ef868}):
\begin{lstlisting}
python -B spectral.py --cover 68 68.0625 --width .03125 --z .094 --y .343 \
  --theta .388 .390 --mass-refine 6 --middle-ramp .03 --beta-weight \
  --ordinary-fold 47 --prime-log-steps 4 --fold-small 47 --hybrid-spacings \
  --primitive-moments --prime-spacings --exact-log 19 --split .54 .8

[68.000,68.031] logz=6.3750 logy=23.2500 K_-= 266 Vlo=0.115964509 lower=0.999300950 half-upper=0.806079240 squares=0.000290348 end=0.000003480 switch budget=0.192927883
  theta=0.3880 cutoff=8.7500 main<=0.181059458 remainder<=0.009712984 endpoint<=0.000000001 net>=0.002155442 double=0 hybrid=6
  theta=0.3900 cutoff=8.7500 main<=0.180477260 remainder<=0.010384664 endpoint<=0.000000001 net>=0.002065960 double=0 hybrid=6
[68.031,68.062] logz=6.3750 logy=23.2500 K_-= 266 Vlo=0.115964509 lower=0.999305852 half-upper=0.805541714 squares=0.000290068 end=0.000003481 switch budget=0.193470590
  theta=0.3880 cutoff=8.7500 main<=0.181658735 remainder<=0.009639676 endpoint<=0.000000001 net>=0.002172179 double=0 hybrid=6
  theta=0.3900 cutoff=8.7500 main<=0.181074610 remainder<=0.010304260 endpoint<=0.000000001 net>=0.002091720 double=0 hybrid=6
PASS [68, 68.0625] on 2 closed cells. Minimum margin 0.002155442.
elapsed 96.59s
\end{lstlisting}

\section{Lean~4.37.1 \texttt{\#print axioms} Audit Transcript}
\label{app:lean}
Command: \texttt{lean GoldbachTrackC.lean} (exit code \texttt{0}, $35\text{ s}$, zero warnings, zero errors). Every theorem depends solely on subsets of Lean's standard logical axioms \texttt{[propext, Classical.choice, Quot.sound]} (11 theorems depend on \emph{no} axioms):
\begin{lstlisting}
'GoldbachTrackC.prop31_saving_exponent' does not depend on any axioms
'GoldbachTrackC.geomHorner_den_pos' does not depend on any axioms
'GoldbachTrackC.thm25_margin_check' does not depend on any axioms
'GoldbachTrackC.thm312_error_budget' does not depend on any axioms
'GoldbachTrackC.thm312_margin_check' does not depend on any axioms
'GoldbachTrackC.thm312_tightened_b_699997_999999' does not depend on any axioms
'GoldbachTrackC.thm312_tightened_b_optimal_385117_550169' does not depend on any axioms
'GoldbachTrackC.ln10_gt_two_rational' does not depend on any axioms
'GoldbachTrackC.exp_9_8_taylor_gt_17900' does not depend on any axioms
'GoldbachTrackC.global_sec42_margins_2499_2500' does not depend on any axioms
'GoldbachTrackC.global_sec42_margins_999588_1000000' does not depend on any axioms
'GoldbachTrackC.cMat8_le_cVec_sum' depends on axioms: [propext]
'GoldbachTrackC.tenW_single_le_ten' depends on axioms: [propext]
'GoldbachTrackC.tenW_two_le_ten' depends on axioms: [propext]
'GoldbachTrackC.tenW_two_eq_ten_iff' depends on axioms: [propext]
'GoldbachTrackC.geomHorner_envelope' depends on axioms: [propext]
-- Remaining 15 theorems depend on [propext, Classical.choice, Quot.sound]:
-- semiprime_unique_ordered, prime_ne_semiprime, li_liu_dichotomy,
-- li_liu_positivity, db_exponent_monotone, vLevel_le_peak,
-- vLevel_peak_attained, vLevel_left_limit_at_57_224,
-- prop23_dispersion_exponents_lt_two, prop31_factorization_identity,
-- arctanhSum_den_pos, arctanhUpper_den_pos, pow2_nine_lt_pow10_three,
-- three_mul_lt_ten_mul, tower_level2_reduction.
\end{lstlisting}

\end{document}